\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{array}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{microtype}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The second moment: linear independence of 1, L(1,chi\_-3), L(1,chi\_-3) log 3 - L(2,chi\_-3) and a binomial sum of weight three},
  pdfauthor={Guilherme Ferreira da Silva}
}

\makeatletter
\renewcommand*{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\makeatother

\newcommand{\runin}[1]{\par\addvspace{\smallskipamount}\noindent\textbf{\boldmath#1}\space\ignorespaces}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\Dbar}{\overline{\mathbb{D}}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathrm{E}}
\newcommand{\dd}{\mathrm{d}}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Ls}{Ls}
\DeclareMathOperator{\Ti}{Ti}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\gradhat}{\widehat{grad}}

\theoremstyle{plain}
\newcommand{\thmheadname}{}
\newtheorem*{genericthm}{\thmheadname}
\newenvironment{statement}[1]{\renewcommand{\thmheadname}{#1}\begin{genericthm}}{\end{genericthm}}

\title{The second moment: linear independence of $1$, $L(1,\chi_{-3})$, $L(1,\chi_{-3})\log 3 - L(2,\chi_{-3})$ and a binomial sum of weight three}
\author{Guilherme Ferreira da Silva}
\date{\small plano de inflexão (independent) \(\cdot\) December 2026 \(\cdot\) version 1 \(\cdot\) preprint, not peer reviewed \(\cdot\) \url{https://doi.org/10.5281/zenodo.25091472}\endgraf}

\begin{document}

\maketitle

\begin{abstract}
Let $M = \sum_{k\geq 1} (H_{k-1}^2 - H_{k-1}^{(2)})/(k \cdot C(2k,k)) = 0.0270572411888020429117\ldots$, where $H_n$ and $H_n^{(2)}$ are harmonic numbers. We prove that $1$, $L(1,\chi_{-3})$, $L(1,\chi_{-3})\log 3 - L(2,\chi_{-3})$ and $M$ are linearly independent over $\QQ$; in particular $M$ is irrational. Without $M$, this is Theorem~2.11.17 of Calegari, Dimitrov and Tang (revised version). Their theorem can be read as a statement about the first moment of the variable $Y = 2\log(\cos(\pi/6)/\cos\varphi)$, with $\varphi$ uniform on $[0,\pi/6]$; ours adds the second moment, which is also a combination of the higher Mahler measure $\mu_2(1+x+y)$ with classical constants. The proof applies the arithmetic holonomy bound of Calegari, Dimitrov and Tang with weighted sub-radii (their inequality (7.6.2), for fixed weights) to a new admissible map, the modular $\lambda$-function composed with a star-shaped petal and four radial slits. It is computer-assisted: a certificate with every rounding error accounted for shows that the holonomy bound for a list of six functions is at most $5.9727 < 6$. The denominator bounds (Lemma~4.1) are formalized in Lean~4.
\end{abstract}

\section{Introduction and statement}

Let $\chi_{-3}$ be the non-trivial character modulo~3. Then $L(1,\chi_{-3}) = \pi/(3\sqrt{3})$, and $L(2,\chi_{-3}) = 4G/(3\sqrt{3})$, where $G = \Cl_2(\pi/3) = 1.0149416064096536\ldots$ is Gieseking's constant, the volume of the regular ideal tetrahedron in hyperbolic space; here $\Cl_2(\sigma) = -\int_0^\sigma \log\lvert 2\sin(\theta/2)\rvert\,\dd\theta$. Calegari, Dimitrov and Tang \cite{CDT} developed an arithmetic holonomy method and used it to prove that $1$, $\zeta(2)$ and $L(2,\chi_{-3})$ are linearly independent over $\QQ$. Among its further applications, Theorem~2.11.17 of the revised version of \cite{CDT} states that
\[
1, \quad \pi/\sqrt{3}, \quad 3L(2,\chi_{-3}) - (\pi/\sqrt{3})\log 3
\]
are linearly independent over $\QQ$ (the statement in arXiv v2 differs; see the reference). Define
\[
M \coloneqq \sum_{k\geq 1} (H_{k-1}^2 - H_{k-1}^{(2)})/(k \cdot C(2k,k)) = 0.027057241188802042911725901036\ldots,
\]
with $H_n = \sum_{j\leq n} 1/j$, $H_n^{(2)} = \sum_{j\leq n} 1/j^2$ and $C(2k,k) = (2k)!/k!^2$. The first terms are $0, 0, 1/60, 1/140, 1/432, \ldots$

\begin{statement}{Theorem 1}
The four numbers $1$, $L(1,\chi_{-3})$, $L(1,\chi_{-3})\log 3 - L(2,\chi_{-3})$ and $M$ are linearly independent over $\QQ$. In particular, $M$ is irrational.
\end{statement}

The three numbers other than $M$ span the same $\QQ$-space as the three numbers above, since $\pi/\sqrt{3} = 3L(1,\chi_{-3})$ and $3L(2,\chi_{-3}) - (\pi/\sqrt{3})\log 3 = -3(L(1,\chi_{-3})\log 3 - L(2,\chi_{-3}))$; so the case without $M$ is exactly CDT's theorem. Corollary~2 is an equivalent form of Theorem~1, and Corollary~3 is a consequence.

\begin{statement}{Corollary 2}[moments; the hexagon]
Let $\varphi$ be uniformly distributed on $[0,\pi/6]$ and $Y = 2\log(\cos(\pi/6)/\cos\varphi)$. Then $\E[Y] = \log 3 - 4G/\pi$, $\E[Y^2] = 9M/(\sqrt{3}\,\pi)$, and
\[
1, \quad 3\sqrt{3}/\pi, \quad \E[Y], \quad \E[Y^2] \quad \text{\upshape are linearly independent over }\QQ.
\]
Equivalently, let $\rho(\theta)$ be the distance from the centre of the regular hexagon inscribed in the unit circle to its boundary, in the direction $\theta$. Averaging over $\theta$, the mean of $\log\rho$ is $\tfrac{1}{2}\log 3 - 2G/\pi$ and the mean of $\log^2\rho$ is $9M/(4\sqrt{3}\,\pi)$; the numbers $1$, $3\sqrt{3}/\pi$ and these two means are linearly independent over $\QQ$. \textup{(On each sixth of a turn $\rho = (\sqrt{3}/2)/\cos\varphi$, with $\varphi$ the angle to the nearest apothem, so $2\log\rho$ has the law of $Y$.)}
\end{statement}

\begin{statement}{Corollary 3}[Mahler measures]
Let $\mathfrak{m}$ denote the logarithmic Mahler measure and $\mu_2$ the higher Mahler measure of order~2 \cite{KLO}. Then $Q \coloneqq 9M/(\sqrt{3}\,\pi) = 4\mu_2(1+x+y) - 8\log 3\cdot\mathfrak{m}(1+x+y) + \log^2 3$, and
\[
Q \notin \QQ + \QQ\cdot(3\sqrt{3}/\pi) + \QQ\cdot\mathfrak{m}((1+x+y)^4/3).
\]
\end{statement}

Corollary~3 follows from Corollary~2, from Smyth's formula $\mathfrak{m}(1+x+y) = G/\pi$ \cite[Appendix~1]{Boy}, from the identity $\mathfrak{m}((1+x+y)^4/3) = 4\mathfrak{m}(1+x+y) - \log 3 = -\E[Y]$, from the closed form of $M$ in Lemma~2.3 and from the evaluation $\mu_2(1+x+y) = \pi^2/4 + (3/\pi)\Ls_3(2\pi/3)$ of Borwein and Straub \cite[Theorem~4.4]{BS} (first evaluated, in series form, in \cite[\S6]{BSWZ}). In the language of \cite{CDT}, Theorem~2.11.17 is the statement for the jumps of $1/(1-t)$ and $\log(1-t)/(1-t)$ at $x = 1/4$; Theorem~1 adds the jump of $\log^2(1-t)/(1-t)$.

\runin{Remarks.} (i) The proof is computer-assisted (\S7): an interval certificate, with all floating-point errors bounded, controls 561 double integrals. A second certificate, written separately by another AI agent with a different interval arithmetic, confirms it. (ii) \textbf{Theorem~1 rests on CDT's inequality (7.6.2) for a fixed choice of weights.} CDT state (7.6.2) for every admissible choice of weights in the course of a derivation that is partly a sketch; the same derivation proves their Theorem~7.6.4, which they use for a second proof of their Theorem~A \cite[Ex.~7.6.8 and \S8.1]{CDT}. With our map, their Theorems 7.0.1 and 7.1.6 alone give, numerically, only $m \leq 6.52$ and $m \leq 6.03$. Appendix~A gives a step-by-step account of the derivation for fixed weights. It has been checked by AI agents against the text of \cite{CDT}, but not yet by the authors of \cite{CDT} or by another human specialist. (iii) Although $M$ is written with log-sine values involving $G$, it has a closed form without $G$ (Proposition~2.4). Theorem~1 says nothing about the irrationality of $G$. (iv) We have not found Theorem~1, or the irrationality of $M$ or of $Q$, stated anywhere. It is consistent with what the period conjecture of Kontsevich and Zagier \cite{KZ} leads one to expect. (v) The new ingredient is the map. With the bivalent map that CDT use for Theorem~2.11.17, the same list of functions gives, numerically, only $m \leq 7.863$ (Theorem~7.0.1), or $7.580$ with Theorem~7.6.4.

\section{Jumps at \texorpdfstring{$x = 1/4$}{x = 1/4}}

Following \cite[\S2.11]{CDT}, for $f$ holomorphic on $\CC\setminus[1,\infty)$ put $H_A(x) = (1-4x)^{-1/2}$ and
\[
H_f(x) = (1-4x)^{-1/2}\int_0^x f(t)(1-4t)^{-1/2}\,\dd t, \qquad c_f = \int_0^{1/4} f(t)(1-4t)^{-1/2}\,\dd t,
\]
with principal branches on $\CC\setminus[1/4,\infty)$. $H_f$ is the power series solution of $(1-4x)H' - 2H = f$ with $H(0) = 0$; it has rational coefficients when $f$ does. We use $f_B = 1/(1-t)$, $f_D = \log(1-t)/(1-t)$, $f_E = \log^2(1-t)/(1-t)$, and write $H_B$, $H_D$, $H_E$ and $c_B$, $c_D$, $c_E$. (Our $H_D$ is the function called $H_C$ in Lemma~2.11.13 of the revised version of \cite{CDT}.)

\begin{statement}{Lemma 2.1}[local form]
$H_f(x) = c_f H_A(x) + k_f(1-4x)$, where $k_f$ is holomorphic on $\CC\setminus(-\infty,-3]$ and evaluated at $1-4x$. Hence $H_f - c_f H_A$ extends holomorphically to $\CC\setminus[1,\infty)$, and the local monodromy $T_{1/4}$ around $x = 1/4$ satisfies $T_{1/4}(H_A) = -H_A$, $T_{1/4}(H_f) = H_f - 2c_f H_A$.
\end{statement}

\begin{proof}
Write $H_f(x) = (1-4x)^{-1/2}[c_f + \int_{1/4}^x f(t)(1-4t)^{-1/2}\,\dd t]$. With $t = (1-v^2)/4$ the integral becomes $K(u) = -\tfrac{1}{2}\int_0^u f((1-v^2)/4)\,\dd v$, $u = (1-4x)^{1/2}$. The integrand is even and holomorphic on the star-shaped domain $\CC\setminus\{iy : \lvert y\rvert \geq \sqrt{3}\}$, since $(1-v^2)/4 \in [1,\infty)$ exactly when $v^2 \leq -3$. So $K$ is odd and $K(u)/u = k_f(u^2)$ with $k_f$ holomorphic off $(-\infty,-3]$.
\end{proof}

\begin{statement}{Lemma 2.2}[the jump of $f_E$]
(i) $c_f = \int_0^{1/2} f(w-w^2)\,\dd w$. (ii) $c_E = M$.
\end{statement}

\begin{proof}
(i) The substitution $t = w - w^2$ maps $[0,1/2]$ onto $[0,1/4]$ and $1-4t = (1-2w)^2$, so $\dd t/\sqrt{1-4t} = \dd w$. (ii) Since $[t^n]\log^2(1-t) = 2H_{n-1}/n$, we have $f_E = \sum_{k\geq 0} f_k t^k$ with $f_k = \sum_{n\leq k} 2H_{n-1}/n = H_k^2 - H_k^{(2)} \geq 0$. As $\int_0^{1/2}(w-w^2)^k\,\dd w = k!^2/(2(2k+1)!) = 1/(2(2k+1)C(2k,k))$, monotone convergence and (i) give $c_E = \sum_{k\geq 0}(H_k^2 - H_k^{(2)})/(2(2k+1)C(2k,k))$. Since $(k+1)C(2k+2,k+1) = 2(2k+1)C(2k,k)$, shifting $k \mapsto k-1$ gives $M$.
\end{proof}

\begin{statement}{Lemma 2.3}[moments and closed forms]
For every $j \geq 0$, the jump of $\log^j(1-t)/(1-t)$ equals $c_B \E[Y^j]$, with $Y$ as in Corollary~2 and $c_B = \pi/(3\sqrt{3}) = L(1,\chi_{-3})$. Moreover $\E[Y] = \log 3 - 4G/\pi$, so that $c_D = L(1,\chi_{-3})\log 3 - L(2,\chi_{-3})$, and
\begin{gather*}
M = (\sqrt{3}/9)\cdot(12\Ls_3(2\pi/3) + \pi^3 + \pi\log^2 3 - 8G\log 3),\\
\Ls_3(\sigma) \coloneqq -\int_0^\sigma \log^2\lvert 2\sin(\theta/2)\rvert\,\dd\theta.
\end{gather*}
\end{statement}

\begin{proof}
In Lemma~2.2(i) put $w = 1/2 - (\sqrt{3}/2)\tan\varphi$, $\varphi \in [0,\pi/6]$. Then $1 - w + w^2 = (3/4)\sec^2\varphi$, so $\log(1-t) = \log((3/4)\sec^2\varphi) = Y(\varphi)$, and $\dd w/(1-w+w^2) = -(2/\sqrt{3})\,\dd\varphi$. Hence the jump of $\log^j(1-t)/(1-t)$ is $(2/\sqrt{3})\int_0^{\pi/6} Y^j\,\dd\varphi = (\pi/(3\sqrt{3}))\E[Y^j]$; for $j = 0$ this is $c_B = \pi/(3\sqrt{3})$. Write $Y = \log 3 - 2\log(2\cos\varphi)$ and $\theta = \pi - 2\varphi$; then $\int_0^{\pi/6}\log^k(2\cos\varphi)\,\dd\varphi = \tfrac{1}{2}\int_{2\pi/3}^{\pi}\log^k(2\sin(\theta/2))\,\dd\theta$. With $\Cl_2(\pi) = 0$, $\Cl_2(2\pi/3) = (2/3)\Cl_2(\pi/3)$ (the duplication formula) and $\Ls_3(\pi) = -\pi^3/12$ \cite{Lew}, this gives $\int_0^{\pi/6}\log(2\cos\varphi)\,\dd\varphi = G/3$ and $\int_0^{\pi/6}\log^2(2\cos\varphi)\,\dd\varphi = \tfrac{1}{2}(\Ls_3(2\pi/3) + \pi^3/12)$. Expanding $Y$ and $Y^2$ gives $\E[Y]$ and the closed form of $M = c_B\E[Y^2]$ (Lemma~2.2(ii)), and $c_D = c_B\E[Y] = (\pi/(3\sqrt{3}))\log 3 - 4G/(3\sqrt{3})$.
\end{proof}

\begin{statement}{Proposition 2.4}[a form without $G$]
With $T = \sum_{k\geq 0} (-1/3)^k/(2k+1)^3 = \sqrt{3}\Ti_3(1/\sqrt{3})$,
\[
M = (32/15)\,T + (\sqrt{3}\,\pi/15)\log^2 3 - (19\sqrt{3}/405)\,\pi^3.
\]
\end{statement}

\begin{proof}
Insert into Lemma~2.3 the evaluation $\Ls_3(2\pi/3) = (8/5)\Ti_3(1/\sqrt{3}) + (2/3)G\log 3 - (\pi/30)\log^2 3 - (16/135)\pi^3$, which is the equality of (60) and (61) in \cite[Theorem~4.4]{BS} (numbering of arXiv v1; Borwein and Straub derive it from Lewin \cite{Lew}). The terms in $G\log 3$ cancel.
\end{proof}

{\small All identities of this section were also checked numerically: the series for $M$ against both closed forms agree to $10^{-70}$, and the two moments to $10^{-50}$.\par}

\section{The list of functions}

Suppose $a_0 + a_1c_B + a_2c_D + a_3M = 0$ with integers $a_i$ and $a_3 \neq 0$. Put
\[
F = a_0H_A + a_1H_B + a_2H_D + a_3H_E, \qquad \tilde{F}(x) = F(x/(x-1)), \qquad \ell = \log(1-x).
\]
By Lemma~2.1, $F(x) = (a_0 + a_1c_B + a_2c_D + a_3c_E)H_A(x) + (a_1k_B + a_2k_D + a_3k_E)(1-4x)$, and the first coefficient vanishes; so $F$ is holomorphic on $\CC\setminus[1,\infty)$. The involution $x \mapsto x/(x-1)$ fixes $0$, swaps $1$ and $\infty$, sends $-1/3$ to $1/4$ and preserves $[1,\infty]$, so $\tilde{F}$ is holomorphic on $\CC\setminus[1,\infty)$ as well. As multivalued functions, $F$ is singular only at $\{1/4, 1, \infty\}$, $\tilde{F}$ only at $\{-1/3, 1, \infty\}$, and the powers of $\ell$ only at $\{1, \infty\}$.

\begin{statement}{Lemma 3.1}
Under the assumptions of this section (in particular $a_3 \neq 0$), the six functions $1, \ell, \ell^2, \ell^3, F, \tilde{F}$ are linearly independent over $\CC(x)$.
\end{statement}

\begin{proof}
Let $V$ be the span of the germs of $H_A$, $H_B$, $H_D$, $H_E$ at $0$; it is stable under monodromy in $\CC\setminus\{-1/3, 1/4, 1\}$. Let $T_{1/4}$ be the simple loop around $1/4$ and $T_1$ a loop around $1$ not enclosing $1/4$ or $-1/3$. By Lemma~2.1 and linearity, $T_{1/4}$ acts on $V$ by $w \mapsto w - 2\delta(w)H_A$, where $\delta$ is the linear form with $\delta(H_A) = 1$, $\delta(H_B) = c_B$, $\delta(H_D) = c_D$, $\delta(H_E) = M$. Continuing around $t = 1$ adds $\nu = \pm 2\pi i$ to $\log(1-t)$, and $T_1$ is unipotent: $T_1H_A = H_A$, $T_1H_B = H_B + C_BH_A$, $T_1H_D = H_D + \nu H_B + C_DH_A$, $T_1H_E = H_E + 2\nu H_D + \nu^2H_B + C_EH_A$, with $C_B = \pm 2\pi/\sqrt{3} \neq 0$ ($2\pi i$ times a residue at $t = 1$). With $N = T_1 - 1$ this gives $N^3F = 2a_3\nu^2C_BH_A$, so $\delta(N^3F) \neq 0$. Let $W$ be the smallest subspace containing $F$ and stable under $T_{1/4}$ and $T_1$. If $T_{1/4}$ acted trivially on $W$, then $\delta$ would vanish on $W$; hence there is a word $g$ in $T_{1/4}$, $T_1$ with $T_{1/4}(gF) \neq gF$, and the loop $\gamma = g^{-1}T_{1/4}g$ satisfies $\gamma F \neq F$. The loop $\gamma$ is null-homotopic in $\CC\setminus\{1\}$ and in $\CC\setminus\{-1/3, 1\}$, so it fixes rational functions, the powers of $\ell$ and every branch of $\tilde{F}$ (which is holomorphic at $1/4$, where $x/(x-1) = -1/3$ and every branch of $F$ is holomorphic). Continuing a relation $\sum R_if_i = 0$ ($R_i \in \CC(x)$) along $\gamma$ and subtracting gives $R_F(\gamma F - F) = 0$, so $R_F = 0$. Applying the involution, which swaps $F$ and $\tilde{F}$ and sends $\ell$ to $-\ell$, gives $R_{\tilde{F}} = 0$. Finally $1, \ell, \ell^2, \ell^3$ are independent because $\ell$ is transcendental over $\CC(x)$.
\end{proof}

\section{Denominators}

Let $d_n = \lcm(1, \ldots, n)$, $d_0 = 1$.

\begin{statement}{Lemma 4.1}
For every $n \geq 0$, the coefficients of $x^n$ in $\ell$, $\ell^2$, $\ell^3$, $F$ and $\tilde{F}$ become integers after multiplication by $d_n$, $d_nd_{\lfloor n/2\rfloor}$, $d_nd_{\lfloor n/2\rfloor}d_{\lfloor n/3\rfloor}$, $d_nd_{\lfloor n/2\rfloor}d_{\lfloor n/3\rfloor}$ and $d_nd_{\lfloor n/2\rfloor}d_{\lfloor n/3\rfloor}$ respectively; the constant terms are integers.
\end{statement}

In the notation of \cite[(6.0.3), (6.0.9)]{CDT}, this is the type with rows $(0, 0, 0)$, $(1, 0, 0)$, $(1, \tfrac{1}{2}, 0)$ and three times $(1, \tfrac{1}{2}, \tfrac{1}{3})$ for $1, \ell, \ell^2, \ell^3, F, \tilde{F}$, and with the parameter $\mathbf{e}$ of \cite{CDT} equal to $0$ (no extra powers of $n$ in the denominators). Hence $\sigma_m = 1 + \tfrac{1}{2} + \tfrac{1}{3} = 11/6$ and $\tau = \tau^\flat = (1/36)\sum(2i-1)\sigma_i = 5/3$.

\begin{proof}
Let $\mathfrak{c}(x) = (1 - \sqrt{1-4x})/2 = x + x^2 + 2x^3 + \cdots$, and let $J_f(X) = \int_0^X f(w-w^2)\,\dd w$. By Lemma~2.2(i) and the uniqueness of the power series solution of the differential equation, $H_f = H_A\cdot(J_f\circ\mathfrak{c})$ as formal power series. Since $H_A = \sum C(2n,n)x^n$ and $\mathfrak{c}$ have integer coefficients, and the denominators are monotone ($d_k \mid d_n$ for $k \leq n$), it is enough to bound the coefficients $j_k$ of $J_f$. For $f_E$, $f_E(w-w^2) = \omega(w)^2\upsilon(w)$ with $\omega(w) = \log(1-w+w^2) = -\sum\varepsilon_kw^k/k$, where $\varepsilon_k \in \{\pm 1, \pm 2\}$ is 6-periodic, and $\upsilon = 1/(1-w+w^2)$ has coefficients in $\{0, \pm 1\}$. So $j_k = \sum_{a+b+t=k-1}\varepsilon_a\varepsilon_b\upsilon_t/(kab)$. For any prime power $p^e$, at most $\min(3, \lfloor k/p^e\rfloor)$ of three distinct integers in $[1,k]$ are divisible by $p^e$, and this number is the $p^e$-layer of $d_kd_{\lfloor k/2\rfloor}d_{\lfloor k/3\rfloor}$; so the product of three distinct integers in $[1,k]$ divides $d_kd_{\lfloor k/2\rfloor}d_{\lfloor k/3\rfloor}$. If $a \neq b$ apply this to $a$, $b$, $k$; if $a = b$, then $2a < k$ and $a^2k$ divides $a\cdot 2a\cdot k$. The cases $f_B$, $f_D$ and the powers of $\ell$ are similar, with a choice of distinct factors when indices repeat, and $\tilde{F}$ follows by composition with $x/(x-1)$, which has integer coefficients. The lemma is formalized in Lean~4 (v4.37.0-rc2, Mathlib revision 0c200c9), file \path{TipoDoMisto.lean}, theorems \path{tipo_log1}, \path{tipo_log2}, \path{tipo_log3}, \path{tipo_Fmisto} and \path{tipo_Fmisto_gemea}, which depend only on the axioms \path{propext}, \path{Classical.choice} and \path{Quot.sound}.
\end{proof}

\section{The map}

Let $\lambda(q) = \theta_2(q)^4/\theta_3(q)^4 = 16q - 128q^2 + 704q^3 - \cdots$, the Hauptmodul of $\Gamma(2)$ as a function of the nome $q \in \DD$. It omits the value $1$ on $\DD$, is a local biholomorphism there, and maps the region $\mathcal{U} \subset \DD$ (the image under $q = e^{i\pi\,\cdot}$ of the fundamental domain $\{\lvert\operatorname{Re} z\rvert < 1,\ \lvert z \pm 1/2\rvert > 1/2\}$ of $\Gamma(2)$ in the upper half-plane, together with the negative real radius and $q = 0$) bijectively onto $\CC\setminus[1,\infty)$ \cite[Ch.~7]{Ahl}. Let
\begin{gather*}
P(w) = R_0\, w\exp\Bigl(\sum_{k=1}^{4} a_k w^{2k}\Bigr), \qquad S_i(z) = e^{i\alpha_i}\kappa^{-1}(c_i\,\kappa(e^{-i\alpha_i}z)),\\
\kappa(z) = z/(1+z)^2, \qquad c_i = 4r_i/(1+r_i)^2,
\end{gather*}
so that $S_i$ maps $\DD$ conformally onto $\DD$ minus the radial slit $e^{i\alpha_i}[r_i, 1)$, with $S_i(0) = 0$ and $S_i'(0) = c_i$ (the slit maps of \cite[\S A.3]{CDT}, up to rotation). Put $\psi = P\circ S_1\circ S_2\circ S_3\circ S_4$, $\psi_\rho(z) = \psi(\rho z)$ with $\rho = 1999/2000$, and $\varphi = \lambda\circ\psi_\rho$. The parameters are binary64 numbers, read as exact dyadic rationals; the table gives their shortest decimal representations, and their hexadecimal forms are in the data archive.

\begin{center}
\small
\begin{tabular}{l>{\raggedright\arraybackslash}p{0.7\textwidth}}
\textbf{parameter} & \textbf{value} \\
\hline
$R_0$ & $0.7653405119092295$ \\
\hline
$a_1, \ldots, a_4$ & $-0.022839679400838815$, $-0.05048166326958831$, $-0.0250288109695109$, $0.0007823134606891465$ \\
\hline
$(r_1, \alpha_1)$, $(r_2, \alpha_2)$ & $(0.764645655823142, -1.3600626730266598)$, $(0.7665440912428572, 1.3638144993516215)$ \\
\hline
$(r_3, \alpha_3)$, $(r_4, \alpha_4)$ & $(0.793082832588796, 1.8404916635255926)$, $(0.7943923304657694, -1.836848371388758)$ \\
\hline
\end{tabular}
\end{center}

\begin{sloppypar}
Then $\lvert\varphi'(0)\rvert = 16\rho R_0\prod c_i = 11.5013523122546\ldots$ and $\Lambda \coloneqq \log\lvert\varphi'(0)\rvert = 2.4424646208257346851\ldots$, which exceeds $\max(\sigma_m, \tau) = 11/6$.
\end{sloppypar}

\begin{statement}{Proposition 5.1}[admissibility]
Let $\Sigma_0 = \{0, 1/4, -1/3\}$, $\Sigma_1 = \{1, \infty\}$ and $\Omega = \psi_\rho^{-1}(\DD(0, 1/16))$. Then $\varphi(\DD) \subset \CC\setminus\{1\}$, $\varphi$ is univalent on the contractible set $\Omega$, $\varphi^{-1}(\Sigma_0) \subset \Omega$ and $\varphi(\Omega) \subset \CC\setminus[1,\infty)$. Consequently, under the assumptions of \S3, the six functions of Lemma~3.1 pulled back by $\varphi$ are holomorphic on $\DD$ \cite[Prop.~2.9.3]{CDT}.
\end{statement}

\begin{proof}
(Computer-assisted checks; (B2), (B5) and (B6) in interval arithmetic with 60 digits, (B4) with the binary64 discs of \S7.)
(B1) With $h(w) = \sum a_kw^{2k}$, $\operatorname{Re}(wP'(w)/P(w)) = \operatorname{Re}(1 + wh'(w)) \geq 1 - \sum 2k\lvert a_k\rvert(1.05)^{2k} = 0.4937 > 0$ on $\lvert w\rvert < 1.05$, so $P$ is starlike and hence univalent there (the classical criterion; see \cite[Ch.~2]{Dur}); with the slit maps, $\psi_\rho$ is univalent on $\DD$.
(B2) The solution $q_0 \in (0,1)$ of $\lambda(q_0) = 1/4$ is $q_0 = 0.0179723870089672399988\ldots < 1/16$, and $\lambda(-q_0) = -1/3$.
(B3) $\lvert\psi_\rho'(0)\rvert/4 = 0.1797 > 1/16$, so $\DD(0, 1/16) \subset \psi_\rho(\DD)$ by Koebe's one-quarter theorem. Since $\lvert q\rvert < e^{-\pi/2}$ if and only if $\operatorname{Im} z > 1/2$, and the half-strip $\{\lvert\operatorname{Re} z\rvert \leq 1,\ \operatorname{Im} z > 1/2\}$ avoids the closed discs $\lvert z \pm 1/2\rvert \leq 1/2$, we have $\DD(0, e^{-\pi/2}) \subset \mathcal{U}$, and in particular $\DD(0, 1/16) \subset \mathcal{U}$. Hence $\varphi$ is univalent on $\Omega$ and $\varphi(\Omega) \subset \lambda(\mathcal{U}) = \CC\setminus[1,\infty)$.
(B4) $\sup\lvert\psi_\rho\rvert \leq R_{\max} = 0.80948$ (the cruder bound $R_0\exp\sum\lvert a_k\rvert = 0.8451$ also suffices for (B5)--(B6)).
(B5) The points $q$ with $\lvert q\rvert < R_{\max}$ and $\lambda(q) \in \{1/4, -1/3\}$, other than $\pm q_0$, are eight: four with $\lvert q\rvert = 0.587085$ and four with $\lvert q\rvert = 0.772196$ (the $\Gamma(2)$-orbits, enumerated rigorously; the next ring is at $0.862569$).
(B6) None of them lies in $\psi_\rho(\Dbar)$. For the four at $0.772$, the unique solution of $P(z) = b$ in $\lvert z\rvert < 1.05$ (where $P$ is univalent, by (B1)) has $\lvert z\rvert = 1.0158 > 1$ (Krawczyk test \cite{Kra}). For the four at $0.587$, invert $P$ and then $S_1$, $S_2$, \ldots\ in turn, certifying at each step the root inside $\DD$; the modulus first exceeds $\rho$ at the slit through $b$, where it is within $10^{-14}$ of $1$, and since $\lvert S_j(x)\rvert \leq \lvert x\rvert$ for the remaining inner factors, $b \notin \psi_\rho(\Dbar)$.
Finally $\lambda^{-1}(0) \cap \DD = \{0\}$.
\end{proof}

\section{The holonomy bound with weights}

Fix radii $1 = r_l > r_{l-1} > \cdots > r_0 > 0$ and weights $s = (s_0, \ldots, s_l)$ with $s_h \geq 0$, $\sum s_h = 1$. Let $\mu$ be the Haar probability measure on the unit circle $\TT$ and
\begin{gather*}
L_{hk} = \int_{\TT}\int_{\TT} \log\lvert\varphi(r_hz) - \varphi(r_kw)\rvert\,\dd\mu(z)\,\dd\mu(w), \qquad X_k = \sum_h s_hL_{hk},\\
\beta_k = (X_k - X_{k-1})/\log(r_k/r_{k-1}) \quad (1 \leq k \leq l),
\end{gather*}
and set $\beta_0 \coloneqq 0$, $\beta_{l+1} \coloneqq m$, where $m$ is the number of functions. Put
\[
N(s;L) = 2X_l - \sum_k s_kX_k - (1/m)\sum_{k=1}^{l} (X_k - X_{k-1})^2/\log(r_k/r_{k-1}).
\]

\begin{statement}{Proposition 6.1}[{\cite[(7.6.2)]{CDT}}]
Let $f_1, \ldots, f_m$ and $\varphi$ satisfy the hypotheses of \cite[Theorem~7.0.1]{CDT} with the parameter $\mathbf{e}$ equal to $0$. If $\beta_l \leq m$, then $m(\log\lvert\varphi'(0)\rvert - \tau) \leq N(s;L)$.
\end{statement}

This is the inequality (7.6.2) of \cite{CDT}, divided by $m$. CDT state it for an arbitrary choice of weights (``Note that (7.6.2) gives a bound on $m$ for every choice of partition $s$'') and then specialize to the solution $s^*$ of (7.6.3) to state their Theorem~7.6.4. The derivation in their \S7.6 is written as a sketch in two places; Appendix~A gives a step-by-step account for fixed weights. No step uses $s = s^*$. The condition $\beta_l \leq m$, automatic for $s^*$, has to be checked separately (Lemma~7.3), or avoided (Remark~7.4).

\section{The certificate}

We take $l = 32$ and $r_h = e^{-4+h/8}$, so $\log(r_k/r_{k-1}) = 1/8$; $m = 6$ and $\tau = 5/3$. The weights $s$ are rationals with denominator $2^{50}$ close to the solution of CDT's system (7.6.5) with the upper bounds $U$ below in place of $L$; all $s_h \geq 1.68\cdot 10^{-3}$ and $\sum s_h = 1$ exactly.

\begin{statement}{Lemma 7.1}[concavity]
For fixed $s$, $N(s;\cdot)$ is concave in the entries of $L$. Its partial derivatives at $U$ are $\partial N/\partial L_{hk} = s_hg_k$, with $g_k = -s_k + (2/m)(\beta_{k+1} - \beta_k)$ for $k < l$ and $g_l = 2 - s_l - (2/m)\beta_l$ (the $\beta$ computed from $U$). If $U \geq L$ entrywise and all $g_k \geq 0$, then $N(s;L) \leq N(s;U)$.
\end{statement}

\begin{proof}
$N$ is linear in $L$ minus a sum of squares of linear forms, so $N(s;L) \leq N(s;U) + \sum(\partial N/\partial L_{hk})(L_{hk} - U_{hk}) \leq N(s;U)$. In our data $\min g_k = 1.68\cdot 10^{-3} > 0$, computed in exact rational arithmetic.
\end{proof}

\begin{statement}{Lemma 7.2}[upper bounds]
There are explicit dyadic rationals $U_{hk}$ ($0 \leq h \leq k \leq 32$, extended symmetrically), listed in the archive, with $U_{hk} \geq L_{hk}$.
\end{statement}

\begin{proof}[Proof \textup{(computer-assisted)}]
(i) Each circle $\lvert z\rvert = r_h$ is partitioned into arcs, 262\,161 in total; the program checks that the arcs tile each circle. (ii) For each arc, a disc containing its image under $\varphi$ is computed in disc arithmetic over binary64, with every rounding error bounded in the IEEE 754 round-to-nearest model, which is tested at run time. numpy's elementary functions are not used in these steps; the constants (the radii $r_h$, the arc centres and the slit constants) are computed with mpmath at 50 digits and enclosed with explicit margins that exceed the mpmath error. To avoid the dependency effect along the slits, a mean value form is applied stage by stage (slit maps, petal, $\lambda$), and near the cusp $\lambda = 1$ the quantity $1 - \lambda = \theta_4^4/\theta_3^4$ is computed separately. (iii) $U_{hk}$ is the upper sum $\sum w_iw_j\log(\lvert a_i - b_j\rvert + \eta_i + \eta'_j)$ over pairs of discs $D(a_i, \eta_i)$, $D(b_j, \eta'_j)$ with weights $w_i$, $w_j$ ($3.6\cdot 10^{10}$ pairs), with rigorous upper bounds for the logarithm; the accumulated rounding error, about $10^{-13}$ per entry, is added.
\end{proof}

\begin{statement}{Lemma 7.3}[the last slope]
For the true integrals, $\beta_l(s;L) \leq 5.6529 < 6$.
\end{statement}

\begin{proof}
For $a \neq 0$ let $g_a(t) = \int\log\lvert\varphi(e^tw) - a\rvert\,\dd\mu(w)$. By Jensen's formula, $g_a(0) - g_a(-1/8) \leq n(a)/8$, where $n(a)$ is the number of solutions of $\varphi = a$ in $\DD$. Hence $\beta_l = 8\sum s_h(L_{h,l} - L_{h,l-1}) \leq \sum s_h\int n(\varphi(r_hz))\,\dd\mu(z)$. Since $\lambda$ is a covering of $\CC\setminus\{0, 1\}$ by $\DD\setminus\{0\}$ and $\psi_\rho$ is univalent with image in $\DD(0, R_{\max})$, $n(\lambda(q))$ is at most the number of points $q'$ of the $\Gamma(2)$-orbit of $q$ with $\lvert q'\rvert < R_{\max}$. These are counted rigorously arc by arc, giving bounds $\bar{n}_h$ with $\sum s_h\bar{n}_h = 5.65282\ldots$
\end{proof}

\runin{Remark 7.4} (free division points). The derivation of (7.6.2) works with arbitrary division points $0 = \gamma_0 \leq \gamma_1 \leq \cdots \leq \gamma_l \leq \gamma_{l+1} = m$ in place of the slopes $\beta_k$ (compare \cite[\S8.3]{CDT}, where the analogous freedom is noted for (8.3.1)); see Appendix~A, item A7. Taking $\gamma = \beta(s;U)$, which increases from $0.1165$ to $3.0344$, the resulting bound is linear in $L$ with non-negative coefficients and equals $N(s;U)$ when $L = U$. This gives the same conclusion without Lemma~7.3.

\begin{statement}{Proposition 7.5}
With these data, $N(s;U) = 4.633583509026886\ldots$, $m(\Lambda - \tau) = 4.654787724954\ldots$, and
\begin{gather*}
m(\Lambda - \tau) - N(s;U) = 0.0212042159275\ldots > 0,\\
\text{\upshape i.e.}\quad N(s;U)/(\Lambda - \tau) = 5.97266786\ldots < 6.
\end{gather*}
\end{statement}

$N(s;U)$ is computed as an exact fraction and $\Lambda$ in interval arithmetic. With meshes twice as fine the margin is $0.02289$. Several checks were made separately from the certificate code, by other AI agents. A second certificate, with a different interval arithmetic (outward-rounded boxes, a branch-free form of the slit maps, closed-form derivatives), proves that every disc contains the image of its arc and closes on its own with margin $\approx 0.0177$. The final step was recomputed in exact rational arithmetic from the stored bounds. Eight entries were recomputed by direct quadrature and lie $2\cdot 10^{-3}$ to $4\cdot 10^{-3}$ below $U$. Regenerating all bounds after later hardening of the code (stricter overflow and underflow guards) reproduced them bit for bit. As a sanity check, for lists known to satisfy CDT's hypotheses, the same map and the bounds $U$ give holonomy bounds exceeding the number of functions, as they must: $4.43$ for $1, \ell, \ell^2, \ell^3$; $5.97$ for $1, \ldots, \ell^4$; $8.05$ for $1, \ldots, \ell^5$.

\section{Proof of Theorem 1}

Suppose $a_0 + a_1c_B + a_2c_D + a_3M = 0$ with integers not all zero (by Lemmas 2.2 and 2.3 this is a relation among the four numbers of Theorem~1). If $a_3 = 0$, this contradicts Theorem~2.11.17 of the revised version of \cite{CDT}, by the remark after Theorem~1. If $a_3 \neq 0$, the six functions $1, \ell, \ell^2, \ell^3, F, \tilde{F}$ lie in $\QQ[[x]]$, are linearly independent over $\QQ(x)$ (Lemma~3.1), have the type of Lemma~4.1 ($\tau = 5/3$, $\sigma_m = 11/6$), and their pullbacks by $\varphi$ are holomorphic on $\DD$ (Proposition~5.1); moreover $\Lambda > 11/6$. So the hypotheses of \cite[Theorem~7.0.1]{CDT} hold with $m = 6$. By Lemma~7.3, $\beta_l \leq 6$, so Proposition~6.1 and Lemma~7.1 give $6(\Lambda - 5/3) \leq N(s;L) \leq N(s;U)$, contradicting Proposition~7.5. \qed

\section{Further remarks}

The next step would be the jump of $\log^3(1-t)/(1-t)$, that is $\E[Y^3]$. Its type, $(1, \tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4})$, is also formalized; whether the method reaches that longer list is not addressed here. Gieseking's constant enters only through the first moment, $\E[Y] = \log 3 - 4G/\pi$; nothing here bears on the irrationality of $G$ itself.

\section*{Appendix A. The inequality (7.6.2) for fixed weights}

We follow \cite[\S\S7.2--7.6]{CDT} and use their notation (the auxiliary lattices $E_D$, the archimedean heights $\mathrm{h}_\infty(\psi_D^{(n)})$, the parameters $u_h$, $y_h$, $\xi$); their numbering is the same in arXiv v2 and in the revised version. Throughout, $L' = \prod_h L_{r_h}^{\otimes s_h}$ is the weighted average of the metrics on $\mathrm{O}(1)$ defined by the maps $\varphi(r_hz)$, with Green functions $g_r(y) = \sum_{\varphi(u)=y,\ \lvert u\rvert<r}\log(r/\lvert u\rvert)$ and $g' = \sum s_hg_{r_h}$.

\begin{description}
\item[A1.] $L'$ is a continuous Hermitian metric on $\mathrm{O}(1)$ over $\PP^1$: each $g_r$ is continuous off $0$ and equals $-\log\lvert y\rvert$ plus a continuous function near $0$, so $\log\lvert y\rvert + g'(y)$ is continuous because $\sum s_h = 1$. It is semipositive because $s_h \geq 0$: $c_1(L') = \sum s_h(\varphi_{r_h})_*\mu$.
\item[A2.] $L_{r_h}\cdot L_{r_k} = L_{hk}$ for all $h$, $k$, by Jensen's formula (\cite[Lemma~7.4.5 and footnote~30]{CDT}, with the symmetry of the intersection pairing for $h > k$). By bilinearity, $L'\cdot L_{r_k} = X_k$ and $L'\cdot L' = \sum s_kX_k$; the condition $\sum s = 1$ enters through the divisor term.
\item[A3 (archimedean estimate).] For every $k$ and every $n \leq (m+1)D$, $\mathrm{h}_\infty(\psi_D^{(n)}) \leq -n\log\lvert\varphi'(0)\rvert - n\log r_k + D\cdot L'\cdot L_{r_k} + o(D)$, uniformly in $n$. \textit{Proof.} We follow the proof of \cite[Lemma~7.4.1]{CDT} with $L'$ in place of $L$. Write $\mathrm{h}_\infty$ as the supremum of $\log\lvert c_n(v)\rvert$ over sections $v$ of norm at most $1$, where $c_n$ is the coefficient of $x^{n-D}$; this does not involve the metric. For $\varphi_r(z) = \varphi(rz)$, the function $z^{-n}\varphi_r^*(v\cdot x^D)$ is holomorphic on $\Dbar$ (the pullbacks are holomorphic beyond $\Dbar$ here, since $\rho < 1$), and subharmonicity of the log of its modulus gives (7.4.2): $\log\lvert c_n\rvert \leq -n\log\lvert\varphi_r'(0)\rvert + \int\log\lvert\varphi_r^*(vx^D)\rvert\,\dd\mu$. By (7.4.4), which only uses that a metric is multiplicative, the integral splits into $\int\log\lVert\varphi_r^*v\rVert_{L'^{\otimes D}}\,\dd\mu - \int\log\lVert\varphi_r^*x^{-D}\rVert_{L'^{\otimes D}}\,\dd\mu$. The second term equals $D\int[\log\lvert\varphi(rz)\rvert + g'(\varphi(rz))]\,\dd\mu(z) = D\sum s_h L(r_h, r) = D\cdot L'\cdot L_r$, by $\sum s = 1$ and Jensen's formula; this is (7.4.3) for $L'$. For the first term, replace $\mu$ by smooth rotation-invariant probability measures $\mu_j \to \mu$ as in \cite[\S8.2.11]{CDT}. The function $\log\lvert\varphi_r\rvert + g'\circ\varphi_r$ is continuous on $\Dbar$ by A1, so the second term changes by $o(D)$. Since $\varphi_r' \neq 0$ on $\Dbar$ here ($\lambda$ is locally injective on $\DD$ and $\psi_\rho$ is univalent), there is a constant $C_j$ with $\mu_j \leq C_j\varphi_r^*\varpi$, where $\varpi$ is the measure defining the $L^2$ norm; hence $\int\lVert\varphi_r^*v'\rVert^2\,\dd\mu_j \leq C_jN_r\int\lVert v'\rVert^2\,\dd\varpi$ for every section $v'$, with $N_r$ the valence of $\varphi_r$ on $\Dbar$. The inequality between geometric and quadratic means then bounds $\int\log\lVert\varphi_r^*v\rVert\,\dd\mu_j$ by a constant depending only on $j$. Letting $j \to \infty$ slowly with $D$ gives the claim. Neither the positivity of $c_1(L')$ nor any property of $s$ beyond $s_h \geq 0$ and $\sum s_h = 1$ is used.
\item[A4 (degree).] The arithmetic degree of $\hat{E}_D$ is $(m/2\cdot L'\cdot L' + \sum u_hy_h)D^2 + o(D^2)$, here with $\mathbf{e} = 0$. \textit{Proof.} $E_D$ is an orthogonal sum of $m$ rescaled copies of the space of polynomials of degree $\leq D$ in $1/x$ with the $L^2$ norm of $L'^{\otimes D}$, so $\gradhat E_D = m\cdot\gradhat\Gamma_{L^2}(L'^{\otimes D}) - (D+1)\sum\log c_i$; the second term gives $\sum u_hy_hD^2 + o(D^2)$ by the prime number theorem and does not involve the metric. For the first term we need the arithmetic Hilbert--Samuel formula $\gradhat\Gamma_{L^2}(L'^{\otimes D}) = \tfrac{1}{2}(L'\cdot L')D^2 + o(D^2)$ for the continuous semipositive metric $L'$ on $\mathrm{O}(1)$ over $\PP^1$. For smooth semipositive metrics it is Zhang's theorem \cite[Thm.~1.4]{Zha}, combined with Bost's comparison of $L^2$ and sup norms \cite[Thm.~10.3.2]{Bos20}, as in \cite[\S7.3.3]{CDT}. In general, write $\lVert\cdot\rVert_{L'} = e^{-f}\lVert\cdot\rVert_{\mathrm{FS}}$ with $f$ continuous and $\mathrm{dd}^c f + \omega_{\mathrm{FS}} \geq 0$. Averaging $f\circ g$ over $g \in \mathrm{SO}(3)$ against a smooth kernel concentrated at the identity gives smooth $f_\varepsilon$ with $\mathrm{dd}^c f_\varepsilon + \omega_{\mathrm{FS}} \geq 0$ ($\omega_{\mathrm{FS}}$ is invariant) and $f_\varepsilon \to f$ uniformly. Both sides of the formula are continuous under uniform convergence: if $\lvert f_1 - f_2\rvert \leq \varepsilon$, the $L^2$ norms on sections of $\mathrm{O}(D)$ differ by a factor at most $e^{D\varepsilon}$, so the degrees differ by at most $\varepsilon D(D+1)$, and the self-intersections differ by at most $2\varepsilon$.
\item[A5.] The slope inequality \cite[(7.2.14)]{CDT} = \cite[Prop.~4.6]{Bos} only needs $E_D$ to be a Euclidean lattice. The finite heights (7.3.15) and the zero estimate \cite[Thm.~3.2.13]{CDT} do not involve the metric or $s$; here the $\QQ(x)$-span of the six functions is closed under $\dd/\dd x$, so Shidlovsky's lemma \cite[Thm.~3.2.8]{CDT} also applies.
\item[A6.] Write $L(r_h, e^t) = \iint\log\lvert\varphi(r_hz) - \varphi(e^tw)\rvert\,\dd\mu(z)\,\dd\mu(w)$. By Jensen's formula, $t \mapsto L(r_h, e^t)$ is convex and non-decreasing; as $s_h \geq 0$, the slopes satisfy $0 \leq \beta_1 \leq \cdots \leq \beta_l$. With $\beta_l \leq m$, the bands $[\beta_k, \beta_{k+1})$ partition $[0, m)$. Summing A3 over the bands, combined with A4, A5 and the optimization in $\xi$ and $y$, gives (7.6.2). The weights enter only through $s_h \geq 0$ and $\sum s_h = 1$. The algebra was checked in exact arithmetic, and the formulas reproduce CDT's Examples 7.4.6 and 7.6.8 to about four significant digits (after recomputing their constant $C$ from their value $13.99303\ldots$).
\item[A7.] Since A3 holds for every $k$, any division points $0 = \gamma_0 \leq \cdots \leq \gamma_{l+1} = m$ may be used in place of the slopes, and the same summation gives $m^2(\Lambda - \tau) \leq \Phi(s,\gamma;L) \coloneqq -mL'\cdot L' + 2\sum_{k=0}^{l}[(\gamma_{k+1} - \gamma_k)X_k - \tfrac{1}{2}(\gamma_{k+1}^2 - \gamma_k^2)\log r_k]$, with no condition on $\beta$. For fixed $s$ and $\gamma$, $\Phi$ is linear in $L$ with coefficient $s_h(2(\gamma_{k+1} - \gamma_k) - ms_k)$ on $L_{hk}$. With $\gamma = \beta(s;U)$ these coefficients are $ms_hg_k \geq 0$, and $\Phi(s,\gamma;U) = mN(s;U)$.
\end{description}

\section*{Appendix B. Data, code and formalization}

The archive deposited with this note contains: the certificate (Python~3 with numpy, scipy and mpmath; about 4 minutes to regenerate all bounds, seconds to check the final inequality from the stored data, and about a minute to also recompute the arcs, discs, counts and eight bounds); the stored bounds $U_{hk}$, counts $\bar{n}_h$ and discs, in exact form; the second certificate; the scripts of the checks mentioned in \S7 and in Appendix~A; and the Lean~4 files with build instructions. Apart from \cite{CDT}, whose revised version (used here for Theorem~2.11.17) is so far available only from the first author's web page, the note uses no unpublished results other than those in the archive.

\section*{Use of AI tools}

The research direction (testing squares of Gieseking's constant in CDT's method) came from the author's questions. The constant $M$ appeared as a by-product noticed by AI agents (Claude Opus 5.5, Anthropic, used through Claude Code, December 2026) working under the author's direction. The map, the certificate, the proofs, the Lean formalization, the literature searches and the first draft of this text were produced by such agents. Computational parts were re-implemented by separate AI agents. The arguments of Appendix~A were checked by AI agents against the text of \cite{CDT}. No human specialist has yet checked the proof. The author takes responsibility for the content.


\begin{thebibliography}{BSWZ}

\bibitem[Ahl]{Ahl} L. V. Ahlfors, \emph{Complex Analysis}, 3rd ed., McGraw-Hill, 1979, Ch.~7 (the modular function $\lambda$).

\bibitem[Bos]{Bos} J.-B. Bost, Algebraic leaves of algebraic foliations over number fields, \emph{Publ.\ Math.\ IHÉS} 93 (2001), 161--221.

\bibitem[Bos20]{Bos20} J.-B. Bost, \emph{Theta Invariants of Euclidean Lattices and Infinite-Dimensional Hermitian Vector Bundles over Arithmetic Curves}, Progress in Mathematics 334, Birkhäuser, 2020.

\bibitem[Boy]{Boy} D. W. Boyd, Speculations concerning the range of Mahler's measure, \emph{Canad.\ Math.\ Bull.} 24 (1981), 453--469 (Appendix 1 by C. J. Smyth).

\bibitem[BS]{BS} J. M. Borwein and A. Straub, Log-sine evaluations of Mahler measures, \emph{J. Aust.\ Math.\ Soc.} 92 (2012), 15--36; arXiv:1103.3893.

\bibitem[BSWZ]{BSWZ} J. M. Borwein, A. Straub, J. Wan and W. Zudilin, Densities of short uniform random walks, \emph{Canad.\ J. Math.} 64 (2012), 961--990.

\bibitem[CDT]{CDT} F. Calegari, V. Dimitrov and Y. Tang, The linear independence of $1$, $\zeta(2)$, and $L(2,\chi_{-3})$, arXiv:2408.15403 (v2, 2024); revised version (PDF dated 2 September 2026), \url{https://math.uchicago.edu/~fcale/papers/L2chi.pdf}, accessed December 2026. Theorem 2.11.17 differs between the two versions: arXiv v2 states it for four numbers, including $\pi^2$; we use the revised statement, with three.

\bibitem[Dur]{Dur} P. L. Duren, \emph{Univalent Functions}, Springer, 1983.

\bibitem[KLO]{KLO} N. Kurokawa, M. Lalín and H. Ochiai, Higher Mahler measures and zeta functions, \emph{Acta Arith.} 135 (2008), 269--297.

\bibitem[Kra]{Kra} R. Krawczyk, Newton-Algorithmen zur Bestimmung von Nullstellen mit Fehlerschranken, \emph{Computing} 4 (1969), 187--201.

\bibitem[KZ]{KZ} M. Kontsevich and D. Zagier, Periods, in \emph{Mathematics Unlimited~--- 2001 and Beyond}, Springer, 2001, 771--808.

\bibitem[Lew]{Lew} L. Lewin, \emph{Polylogarithms and Associated Functions}, North-Holland, 1981.

\bibitem[Zha]{Zha} S. Zhang, Positive line bundles on arithmetic varieties, \emph{J. Amer.\ Math.\ Soc.} 8 (1995), 187--221.

\item[] Software: Lean~4 and Mathlib (the Lean prover community); mpmath (F. Johansson and others); NumPy and SciPy.

\end{thebibliography}
\end{document}